\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.91]{helvet}

\usepackage{microtype}
\usepackage[letterpaper,textwidth=6.43in,top=1.36in,textheight=8.30in,headheight=15pt,headsep=12pt,footskip=21pt]{geometry}
\usepackage{booktabs,array,tabularx,enumitem,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15364B}
\definecolor{teal}{HTML}{00615E}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,
 pdftitle={Strongly Polynomial Weighted Bipartite Matching in O\string_epsilon(m\string^(1+epsilon)) Operations by Binary Isolation},
 pdfauthor={Kazuki Matoya},pdfsubject={Algorithms and data structures},
 pdfkeywords={weighted bipartite matching, assignment problem, deterministic isolation, strongly polynomial algorithms, Lean 4}]{hyperref}
\usepackage{bookmark}
\setlist{nosep,leftmargin=1.65em,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\ot}{\widetilde{O}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\thinspace #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\thinspace #1}}
\newcommand{\repo}{https://github.com/tomabou/weighted_bipartite_matching_near_linear}
\newcommand{\src}[2]{\href{\repo/blob/main/#1}{\code{#2}}}
\newcommand{\PM}{\operatorname{PM}}
\newcommand{\Opt}{\operatorname{Opt}}

\newcommand{\Ready}{\mathsf{Ready}}
\newcommand{\titletext}{Strongly Polynomial Weighted Bipartite Matching\\[4pt]in \(O_\varepsilon(m^{1+\varepsilon})\) Operations by Binary Isolation}
\title{\vspace{-3em}\Large\bfseries\color{ink}\titletext\par\vspace{-10pt}}
\author{\large Kazuki Matoya}
\date{\vspace{-8pt}\small
  \href{\repo}{Lean 4\enspace\textperiodcentered\enspace
    \texttt{github.com/tomabou/weighted\_bipartite\_matching\_near\_linear}}}
\begin{document}
\maketitle
\vspace{-2.8em}
\begin{abstract}
For every fixed \(\varepsilon>0\), we give a deterministic strongly
polynomial algorithm for weighted bipartite matching with arbitrary real
weights. On a list of \(m\) edges it uses \(O_\varepsilon(1+m^{1+\varepsilon})\)
unit-cost arithmetic, comparison and data-access operations. It returns both
a minimum-cost perfect matching, detecting infeasibility, and a
maximum-weight matching of unrestricted cardinality.

The main step is to recover a matching from a weighted edge filter. The
filter preserves all optima and expresses every surviving cost as a
difference of vertex prices, even on edges in no perfect matching. We
apply it repeatedly with binary costs that vanish on a designated forest.
After a block of residue tests, contracting the surviving forest leaves
no short cycle. A greedy scan can then move at least a quarter of the
remaining nonforest edges into the forest. This replaces two unweighted
matching searches in the earlier \(O(m\sqrt n)\) algorithm. Increasing the
fixed depth of its dynamic data structure gives the desired exponent.

A Lean 4 proof connects correctness and the operation count to the same
costed program. For rational inputs of binary length \(B\), the reduced
numbers in its arithmetic trace use \(O_\varepsilon((B+1)^{10})\) bits
each and \(O_\varepsilon((B+1)^{11})\) bits in total.

\end{abstract}
\section{Introduction}\label{sec:intro}

Suppose we can delete edges until every remaining perfect matching
is optimal. How quickly can we exhibit one? With zero costs we may
get back the whole graph. Even a unique optimum may be hidden among
many edges that occur in no perfect matching.

In earlier work \cite{Matoya}, the weighted step on a feasible simple
graph of \(s\) edges takes \(O((s+1)^{5/4})\) operations. Finding a
perfect matching before this step and another afterwards leaves
the classical \(O(m\sqrt n)\) bound for cardinality matching \cite{HK}
in the analysis. We remove both searches and reduce the exponent
of the weighted step to any fixed number greater than one.

\begin{theorem}[Main result]\label{thm:main}
For every \(\varepsilon>0\) there are a deterministic program and a
positive integer \(C_\varepsilon\) such that, given the two side sizes
and \(m\) numbered bipartite edges with arbitrary real weights, the
program returns
\begin{enumerate}[label=\textup{(\roman*)}]
\item a minimum-cost perfect matching, or \(\mathsf{none}\) exactly
when none exists, and
\item a maximum-weight matching of unrestricted cardinality.
\end{enumerate}
In the model of Section~\ref{sec:model} it uses
\(T\le C_\varepsilon(1+m^{1+\varepsilon})\) operations. The answers,
\(T\) and the trace of at most \(3T\) numbers are independent of
initial scratch memory. On rational inputs of binary length
\(B_{\rm in}\), the answers are exact over the rationals. The reduced
trace entries use at most \(C_\varepsilon(B_{\rm in}+1)^{10}\) bits
each and \(C_\varepsilon(B_{\rm in}+1)^{11}\) bits in total,
with multiplicity.
\end{theorem}

Both answers use original records. We allow the empty matching in (ii),
parallel edges, ties, negative costs, isolates, unequal sides and empty
lists. Here \(n\) counts vertices on both sides and \(m\) counts all records.

\subsection{What the exponent measures}

The program fixes an integer \(k\ge3\) before seeing the input. It
satisfies the more concrete estimate
\begin{equation}\label{eq:power}
 T^{4k}\le A_k(m+1)^{4k+1}.
\end{equation}
Thus \(4k\varepsilon\ge1\) suffices. The number of operations is
independent of the magnitude and separation of the weights. The bit
bound supplies the other part of strong polynomiality on rational
inputs. Evaluating a rational operation on a Turing machine can take
many bit operations. The theorem counts it at unit cost.

For a fixed \(\delta>0\), on sparse graphs with \(m=\Theta(n)\) we
obtain \(O_\delta(n^{1+\delta})\) operations in place of the
\(O(n^{3/2})\) estimate of~\cite{Matoya}. On dense simple graphs with
\(m=\Theta(n^2)\), taking \(\varepsilon=\delta/2\) gives
\(O_\delta(n^{2+\delta})\) in place of \(O(n^{5/2})\).
There is also a refinement for multigraphs. If \(d\) counts distinct
endpoint pairs, only the initial and final scans need pay for all
copies, giving \(O_\varepsilon(1+m+d^{1+\varepsilon})\)
operations (Corollary~\ref{cor:support}). For perspective, on a star
of \(m\) negative-weight edges an exact deterministic algorithm must
inspect every weight. Turning any uninspected weight positive would
change the unique unrestricted optimum.

The quantifiers in Theorem~\ref{thm:main} are important. The constants
and the program depend on \(\varepsilon\). We do not obtain a single
\(m^{1+o(1)}\) bound or a linear bound up to logarithmic factors.
The result is asymptotic. In the verified program even a simple
subproblem with \(2^{7600}\) edges takes the elementary augmenting
path branch (Section~\ref{sec:time}).

\subsection{Exact matching and minimum-cost flow}

Kuhn's Hungarian method \cite{Kuhn} makes the role of prices explicit.
With feasible prices, shortest augmenting paths and Fibonacci heaps,
one search takes \(O(m+n\log n)\) operations \cite{FT}. This gives
the classical \(O(nm+n^2\log n)\) bound for assignment with arbitrary
costs. For integral costs bounded in absolute value by \(W\ge2\),
Gabow and Tarjan \cite{GT} obtain the \(m\sqrt n\) dependence of
cardinality matching up to a scaling factor logarithmic in \(nW\).
Van den Brand et al.\ \cite{vdb} give a randomized algorithm for
weighted bipartite matching that is especially effective on moderately
dense graphs.

\begin{table}[tbp]
\centering\small
\caption{Selected exact bounds applicable to bipartite assignment.
Take \(m>0\) and suppress isolated vertices.
Here \(W\) bounds absolute integer costs, and \(\ot\) hides powers of
\(\log n\). The bounds use the respective papers' models.
The last two rows count exact arithmetic, comparisons and data access.}
\label{tab:related}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xlll@{}}
\toprule
Approach & Bound & Costs & Randomized\\
\midrule
Augmenting paths \cite{Kuhn,FT}& \(O(nm+n^2\log n)\)&Real&No\\
Cost scaling \cite{GT}& \(O(m\sqrt n\log(nW))\)&Integer&No\\
Weighted matching \cite{vdb}& \(\ot((m+n^{3/2})\log^2 W)\)&Integer&Yes\\
Flow \cite{Chen}& \(m^{1+o(1)}\)& \(W=n^{O(1)}\)&Yes\\
Flow \cite{Det}& \(m^{1+o(1)}\)& \(W=n^{O(1)}\)&No\\
Flow \cite{Wice}, expected& \(m\log^{O(1)}(n+W)\)&Integer&Yes\\
\midrule
Earlier algorithm \cite{Matoya}& \(O(m\sqrt n)\)&Real&No\\
This paper & \(O_\varepsilon(m^{1+\varepsilon})\)&Real&No\\
\bottomrule
\end{tabularx}
\end{table}

To see why minimum-cost flow bounds apply, orient each assignment edge
from left to right with unit capacity. Supply one unit at each left
vertex and demand one at each right vertex. Integral feasible flows
correspond exactly to perfect matchings. For polynomially bounded
integer data, Chen et al.\ \cite[Theorem~1.1]{Chen} and van den Brand et al.\
\cite[Theorem~1.1]{Det} obtain randomized and deterministic almost-linear time,
respectively. For general integer
costs their bounds retain a logarithmic dependence on the cost range.
Wice \cite[Theorem~7.1]{Wice} reports an expected word-RAM time
of \(O((m+n)\log^{O(1)}(n+W))\) for integer flow data bounded by \(W\).
These results cover more general networks and can give sharper bounds
on bounded integers. Clearing rational denominators can make \(\log W\)
grow with the input bit length even on a fixed graph. For arbitrary
reals a common integer scaling need not exist. This is why the absence
of a numerical parameter in the last two rows of Table~\ref{tab:related}
matters.

\paragraph{Strong polynomiality for flow.}
Orlin's strongly polynomial algorithm \cite{Orlin}
solves uncapacitated minimum-cost flow in
\(O(n\log n\,(m+n\log n))\) time. In the assignment reduction,
the unit supply at a left vertex already bounds the flow on each
outgoing edge. Thus even the uncapacitated problem suffices. The
special structure used here is that feasible integral solutions
consist of disjoint edges. In particular, a single demand vector is
available before we know any feasible solution, and the final forest
can be solved by forced choices.

\subsection{From isolation to a sequential algorithm}

The isolation lemma of Mulmuley, Vazirani and Vazirani \cite{MVV}
makes a minimum-weight member of a nonempty set family unique with high
probability. A more specific antecedent is the deterministic
construction of Fenner, Gurjar and Thierauf \cite{FGT} for bipartite
perfect matching. They use nonzero alternating sums on short cycles to
remove edges from the union of minimum-weight perfect matchings
\cite[Lemma~3.2 and Corollary~3.3]{FGT}. In successive rounds the girth
of this union grows. Svensson and Tarnawski \cite{ST} extend the
isolation approach to general graphs.

Particularly close to our argument is the recent preprint of
Song and Yue \cite{SY} on deterministic strongly polynomial maximum
flow. They report an \(O(n)+m^{1+o(1)}\) bound for arbitrary real
capacities. In assignment the capacities can all be one and the
arbitrary reals occur in the objective. Their forest construction
\cite[Section~1.3 and Lemma~8.5]{SY} uses binary restrictions of
optimal transshipment supports, suppresses degree-two paths and
reduces the cycle rank. Their tests use bits of powers of arc indices
and a Vandermonde argument.

Here the filter may return a strict superset of the union of optimal
matchings. The key is a price equality on \emph{every surviving edge}.
It eliminates a cycle even when none of its edges belongs to a perfect
matching. We use small integer moduli to distinguish one edge from the
others on a short cycle. The tests are separate calls, with deletions
carrying the restrictions imposed by earlier calls. We never combine
the costs into a large scalar objective.

We maintain a forest whose edges are assigned cost zero in a block of
tests. On the surviving forest the price for each test is constant on
every component. The cycle argument now applies after contracting
these components. The resulting graph is sparse enough to transfer a
constant fraction of its edges into the forest. The quantity that
decreases geometrically is simply the number of edges outside the
forest. Repetition leaves a feasible forest, where forced edges recover
a matching. The reduction is sequential. It gives neither a parallel
depth guarantee nor a single universal isolating weight assignment.

\paragraph{Dependence on the earlier algorithm.}
We use the dynamic price and direction queries and the update analysis
of~\cite{Matoya}. Their connection to decremental flow via duality is
discussed there and in~\cite{Dual}. We change the initialization so that
every call needs only existence of a perfect matching, and show that a
fixed but arbitrarily large recursion depth gives a small enough cost
per call. We check polynomial bit lengths on the full program, including
the size-dependent choice of branch. Related formal work in Isabelle/HOL
includes primal--dual analysis of the Hungarian method \cite{PD} and
capacity scaling for minimum-cost flows \cite{Capacity}.

Section~\ref{sec:model} states the filter specification.
Section~\ref{sec:isolation} gives the reduction using binary costs.
Section~\ref{sec:filter} derives the filter from the earlier dynamic
procedure. Section~\ref{sec:time} combines the costs and handles general
inputs. Sections~\ref{sec:bits} and~\ref{sec:formal} give the size
bounds and describe the Lean proof.

\section{The program model and the filter}\label{sec:model}

\subsection{Data and charges}

An instance is \((n_L,n_R,E)\), where \(E\) is a list of records
\((i,u,v,c)\). The natural numbers \(i\) are distinct, and the endpoints
are integers \(0\le u<n_L\), \(0\le v<n_R\). The identifiers need not
be consecutive. A matching is a list of input records with no repeated
endpoint on either side. A perfect matching covers both sides.
We ignore order in comparisons between solutions. The well-formedness
conditions are input promises. No witness of feasibility is supplied.

We use the costed language of~\cite{Matoya}. Evaluating a finite
expression on an input and a store gives a value, a final store and
a charge. Scalars are Booleans, natural indices and real weights.
Constants zero and one, a scalar comparison, a Boolean operation,
addition, subtraction and multiplication each cost one. A quotient
costs two including a zero test, and returns zero for a zero divisor.
Index subtraction truncates at zero and the quotient of indices rounds
down. There is no conversion that reads the digits of a real.
A fixed-arity constructor or projection handles references in constant
time. Opening a list cell or a binary tree node reveals only its immediate
fields.

\begin{center}\small
\begin{tabularx}{.98\linewidth}{@{}lX@{}}
\toprule
Expression & Charge including control and reference operations\\
\midrule
Pure pair or branch & One, plus the two components or the test and the selected arm.\\
Pure scan & Six per cell plus its body, and one for the empty tail.\\
Pure bounded loop & Six per executed step plus its body, and two if fuel runs out.\\
Stateful sequence & Three beyond the two calls, or four if the original input is passed on.\\
Indexed read or write & Two or five in total, respectively.\\
\bottomrule
\end{tabularx}
\end{center}

Loop bounds and initial accumulators are evaluated and charged.
For example, a fixed power \(x^a\) by repeated multiplication takes
\(4a+1\) operations in the corresponding expression. Arrays allow
one current value at one index to be read or written. Clearing an
entire array, comparing two vectors, applying a matrix, and searching
a set are unavailable as primitives. Our use of an incidence matrix
below describes identities proved about operations on individual
entries. Each address used in a residue test encodes just the two endpoints
of one edge. We use no packing of independent scalar computations.

\subsection{Two guarantees from one call}

For the rest of this section and the next two, take a simple graph
\(G\) with \(q\) vertices per side, \(s\) edges and at least one perfect
matching. Write \(\PM(G)\) for its perfect matchings and \(\Opt(G,c)\)
for those minimizing the sum of the costs \(c\). Fix a common size
parameter \(L\ge16\) with \(s+2q\le M=2^L\). We use a routine
\(R_k(L,G)\) on a graph carrying its current costs. For a value of
\(L\) accepted by the test of Theorem~\ref{thm:filter}, it returns a
sublist \(S\) of the edges with
\begin{align}
 \PM(S)&=\Opt(G,c),\label{eq:opt}\\
 c_e&=(B\pi)_e=\pi_{L,u}-\pi_{R,v}
       \quad\text{for every }e=uv\in S,\quad
       \text{for some common price vector }\pi .\label{eq:tight}
\end{align}
Here \(B\) takes left minus right endpoint values. The subscripts
\(L,R\) on prices designate sides. The price is an existence guarantee.
The calling program sees only the surviving records. Later calls use
the same \(L\), since deleting edges preserves the size inequality.

Condition~\eqref{eq:opt} alone permits cycles whose edges are wholly
irrelevant to a solution. Consider the four diagonal edges and the four
edges in \(\{0,1\}\times\{2,3\}\) in Figure~\ref{fig:unused}.
Rows 2 and 3 force their diagonal edges, and the other two diagonal
edges are then forced as well. Returning all eight edges meets
\eqref{eq:opt} for any costs. With the costs shown, the alternating
sum around the off-diagonal square is one. Any gradient has sum zero
around this square, so \eqref{eq:tight} requires a deletion.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.77cm,y=.62cm,font=\small]
  \foreach \i in {0,1,2,3} {
    \node[font=\scriptsize] at (\i,.73) {\(\i\)};
    \node[font=\scriptsize] at (-.8,-\i) {\(\i\)};
    \foreach \j in {0,1,2,3}
      \draw[gray!32] (\i-.5,-\j-.5) rectangle ++(1,1);
    \fill[ink!11] (\i-.49,-\i-.49) rectangle ++(.98,.98);
    \node[ink] at (\i,-\i) {\(0\)};
  }
  \draw[teal,thick,rounded corners=2pt] (1.55,.45) rectangle (3.45,-1.45);
  \node[teal] at (2,0) {\(\mathbf{1}\)};
  \foreach \x/\y in {3/0,2/-1,3/-1} \node[teal] at (\x,\y) {\(0\)};
  \draw[->,ink!68,thick] (4.25,-1.5) -- (5.85,-1.5);
  \begin{scope}[shift={(7.2,-.2)}]
    \draw[teal,thick] (0,0) -- node[above] {\(1\)} (3,0)
          -- node[right] {\(0\)} (3,-2.6)
          -- node[below] {\(0\)} (0,-2.6) -- node[left] {\(0\)} cycle;
    \foreach \x/\y/\lab in {0/0/L_0,3/0/R_2,3/-2.6/L_1,0/-2.6/R_3}
      \node[draw=ink,circle,text=ink,fill=white,inner sep=2pt] at (\x,\y) {\(\lab\)};
  \end{scope}
\end{tikzpicture}
\caption{A unique perfect matching can coexist with an unused cycle.
Blanks denote missing edges. The shaded diagonal is forced. The four
outlined costs cannot all be price differences.}\label{fig:unused}
\end{figure}

\section{Isolating a perfect matching with binary costs}\label{sec:isolation}

We first give a reduction that works for \emph{any} filter with
\eqref{eq:opt} and \eqref{eq:tight}. Its cost is measured separately
from the implementation of the filter. The main invariant is a
partition of the surviving records into a forest \(F_0\) and a list
\(R\) of other edges. Edges can disappear from either list. A surviving
edge moves from \(R\) to \(F_0\) at most once.

\begin{theorem}[Binary isolation]\label{thm:iso}
Let \(s+2q\le 2^L=M\) and \(L\ge16\). From a feasible simple instance,
a minimum-cost perfect matching can be recovered with one filter call
at the input costs, \(O((L+1)^9)\) calls at costs in \(\{0,1\}\), and
\(O(M(L+1)^{10})\) further operations. All calls are on feasible simple
subgraphs at the same \(L\).
\end{theorem}

\subsection{The tests}

Give edge \(uv\) the address \(x_{uv}=qu+v<2^{2L}\). These addresses
are distinct by simplicity. Set
\[
 h_*=L+2,\qquad \tau_*=2h_*\cdot 2L+1,\qquad b_*=8(\tau_*+1)^2 .
\]
A block consists of \(b_*^2\) tests followed by one scan for merging
components. The following pseudocode uses the original records, with
temporary copies for each call.
\begin{center}
\begin{minipage}{.97\linewidth}
\hrule\smallskip
\small
\textbf{Isolate}\((G,L)\)\\[2pt]
\(\quad F_0\gets\varnothing\), \(\ R\gets R_k(L,G)\)\\
\(\quad\)\textbf{repeat} \(3(L+1)\) times\\
\(\qquad\)\textbf{for} \(d=1,\ldots,b_*\) and then each \(a=0,\ldots,b_*-1\)\\
\(\qquad\quad\)Copy \(F_0\) with costs zero and \(R\) with costs
\(\mathbf 1[x_{uv}\bmod d=a]\).\\
\(\qquad\quad\)Filter the concatenation of the copies at level \(L\).\\
\(\qquad\quad\)Keep in both lists exactly the addresses in the result.\\
\(\qquad\)Rebuild components from the surviving \(F_0\).\\
\(\qquad\)\textbf{for} each edge of \(R\) in order\\
\(\qquad\quad\)If it joins two components, unite them and move this edge to \(F_0\).\\
\(\quad\)\textbf{return} the original records selected by peeling \(F_0\cup R\).
\smallskip\hrule
\end{minipage}
\end{center}

The first call makes every surviving perfect matching optimal for the
input costs. Every later call preserves at least one perfect matching
by~\eqref{eq:opt}. Reinstating the original costs does not change
feasibility. Thus induction proves the promise for the next call
and optimality for the initial objective. A price vector obtained
existentially for a test still certifies~\eqref{eq:tight} with
\emph{that test's costs} on the survivors at the end of the block.

\begin{lemma}[Separating one edge]\label{lem:residue}
In any set of at most \(2h_*\) distinct addresses, any designated
member is the only one in its residue class for some tested modulus.
\end{lemma}
\begin{proof}
A nonzero difference of two addresses has absolute value less than
\(2^{2L}\), so it has at most \(2L\) distinct prime factors. The
differences from the designated address together exclude fewer than
\(\tau_*\) primes.

For completeness, put \(a_0=b_*/2\) and let \(\pi_{\rm pr}(x)\) count
primes up to \(x\). The largest term of the binomial expansion gives
\[
 2^{a_0}\le\frac{4^{a_0}}{2a_0+1}
 \le \binom{2a_0}{a_0}
 \le b_*^{\pi_{\rm pr}(b_*)}
 \le 2^{(2\tau_*+3)\pi_{\rm pr}(b_*)}.
\]
Indeed \(2^{a_0}\ge2a_0+1\) for \(a_0\ge3\). For each prime \(p'\),
the exponent in the binomial coefficient is a sum of differences
\(\lfloor 2a_0/(p')^j\rfloor-2\lfloor a_0/(p')^j\rfloor\), each
zero or one, over powers up to \(2a_0\). Its prime power contribution
is at most \(2a_0\). The last inequality uses
\(\tau_*+1\le2^{\tau_*}\). Since \(a_0\ge(2\tau_*+3)\tau_*\), a prime
remains. Take it as \(d\) and the designated residue as \(a\).
\end{proof}
All moduli are tried. The program has no primality test. Other addresses
outside the specified set may have the same residue.

\subsection{Why a block removes a constant fraction}

After all tests of a block, contract each component of the surviving
\(F_0\), treating isolated vertices as singleton components.
Place the edges still in \(R\) on these vertices and forget their
orientation. Denote the resulting multigraph by \(Q\). This graph
is used only for the proof.

\begin{lemma}\label{lem:girth}
The graph \(Q\) has no cycle of length at most \(2h_*\), including
loops and pairs of parallel edges.
\end{lemma}
\begin{proof}
Every edge on such a cycle was in \(R\) throughout the tests.
Lemma~\ref{lem:residue} gives a test assigning cost one to exactly
one of them, say \(f\). Its price is constant along each surviving
forest component, so it descends to \(Q\). Around the rest of the cycle
each cost is zero, hence successive prices are equal regardless of
the orientation. The endpoints of \(f\) have equal prices, contradicting
its cost one. This also works for a path of length zero or one.
\end{proof}

\begin{lemma}\label{lem:geometric}
If \(r,r'\) are the lengths of \(R\) before and after a whole block,
then \(4r'\le3r\). The updated \(F_0\) is a forest.
\end{lemma}
\begin{proof}
Let \(v\) be the number of nonisolated vertices of \(Q\) and \(r_0\)
its edge count. Every nonempty subgraph has a vertex of degree at
most two. Otherwise, starting at any vertex of a minimum-degree-three
subgraph, extend two branches at each vertex to depth \(h_*\), avoiding
the incoming edge. A repeated vertex, including a collision of branches,
would give a cycle of length at most \(2h_*\). The leaves alone would
number \(2^{h_*}>2q\), which is impossible. Removing low-degree vertices
in turn now gives \(r_0\le2v\).

The scan starts with the vertices of \(Q\) separate. At the first
incident edge of any nonisolated vertex, that vertex is still alone
and therefore participates in a union. Each successful union uses one
edge with two endpoints, so at least \(v/2\) edges move to \(F_0\).
They preserve acyclicity since they join distinct components. Hence
\[
 r'\le r_0-v/2\le3r_0/4\le3r/4 .
\]
Rebuilding from surviving forest edges matters here. A connection
through a deleted forest edge could invalidate the starting partition.
\end{proof}

Initially \(r\le M\). Three blocks give a factor at most
\((3/4)^3<1/2\), so \(3(L+1)\) blocks leave \(r<1\). The remaining
forest has a perfect matching, necessarily unique since the symmetric
difference of two distinct perfect matchings contains a cycle.

\subsection{Recovering the records and charging the scans}

In a nonempty feasible forest with \(q'\) vertices on each side,
there are fewer than \(2q'\) edges and no isolated vertex. Some left
vertex has degree one. Its incident edge is forced, so deleting its
two endpoints leaves a feasible forest. This proves the correctness
of peeling, with the empty forest as the base case.

For each column store its list of incident rows. For each row \(u\)
store the count \(a_u\) and sum \(z_u\) of its remaining column indices.
If \(a_u=1\), its unique neighbor is \(z_u\). A depth-\(L\) binary
trie stores such candidates, with one candidate from either nonempty
child at each internal node. Output the pair \((u,z_u)\) at the root,
scan column \(z_u\) and subtract one and the column index from the
two fields of each incident row, updating its candidate along one trie
path. The selected row becomes empty automatically. Each column list
is scanned at most once. One outer iteration per surviving edge suffices,
including idle iterations when the candidate set is empty. Restore
records by a final lookup on endpoint pairs.

For clarity, a depth-\(j\) trie follows \(j\) binary choices, using
integer quotient and subtraction to obtain address bits. Opening a
cell and rebuilding a node involve a fixed number of references per
level. The certified lookup and update bounds are \(151j+42\) and
\(231j+65\), respectively. A test computes each residue by
\(x-d\lfloor x/d\rfloor\), registers the returned addresses in a
depth-\(2L\) trie and looks up each surviving candidate from both
lists. Copying and matching records adds at most
\(3000(L+1)(M+1)\) operations per test. A list of tests is built by
two nested range scans in at most \(400(b_*+1)^2+250\) operations.

For the merge scan, label the two sides by \(2u\) and \(2v+1\).
A depth-\(j\) trie with \(j=L+1\) stores parent and size, defaulting
to a singleton. Link the smaller root below the larger, storing the
sum at the parent and leaving the child's old size unchanged. Sizes
at least double on every strict parent step. The size bound \(2^j\)
allows exactly \(j\) lookups, remaining at the root once found.
With \(D_j=(151j+120)j+20\) per search, two searches and at most
one link per edge give at most
\[
 (2D_j+1500(j+1)+650)M+90
\]
operations for rebuilding and merging. Peeling and restoration use
\(O(M(L+1))\) operations in all, by the bound on total column scans
and the trie costs.

\begin{proof}[Proof of Theorem~\ref{thm:iso}]
The feasibility invariant, Lemma~\ref{lem:geometric} and peeling give
correctness. There are \(1+3(L+1)b_*^2\) calls. Since
\(b_*=O((L+1)^4)\), the test costs outside the calls sum to
\(O(M(L+1)^{10})\). The \(3(L+1)\) merge scans and the final recovery
fit this bound.
\end{proof}

\section{A costed filter at arbitrary fixed depth}\label{sec:filter}

\begin{theorem}[Filter]\label{thm:filter}
Fix an integer \(k\ge 1\) and put
\[
 p=4k,\qquad H=16k,\qquad J=96k,\qquad D=HJ,\qquad
 U=2^{5+\lfloor L/D\rfloor},\qquad e=D+2J+10H+20 .
\]
There is a deterministic test \(\mathsf{Ready}_k(L)\) costing
\(\operatorname{poly}_k(L+2)\) operations that accepts every sufficiently
large \(L\). On acceptance, a single program \(R_k(L,G)\) satisfies
\eqref{eq:opt} and \eqref{eq:tight} for every feasible simple input
with \(q\) vertices on each side and \(s+2q\le M=2^L\).
For some integer \(a_k\), its cost, including initialization and output,
is at most \((L+2)^{a_k}U^e\).
For any fixed additional polynomial factor in \(L\), the \(p\)-th power
of the resulting bound is at most \(M^{p+1}\) for all sufficiently large \(L\).
\end{theorem}

The two parameters \(H\) and \(J\) serve different purposes.
Increasing the number \(H\) of dynamic levels makes rebuilding cheaper
relative to \(M\). A deeper hierarchy also increases the loss in two
approximate queries. Increasing \(J\) reduces the exponent paid for that
loss. We will obtain the ratio
\[
 \frac{e}{D}=1+\frac{2}{H}+\frac{10}{J}+\frac{20}{D}.
\]
We use the local constructions of \cite{Matoya} and specify the
parameters at which they are invoked. Its final time estimate
\cite[Proposition~12]{Matoya} is for \(H=16\) and \(J=96\).
The general statements used here are in the accompanying Lean development.
We omit the common namespace prefix \code{WM}.

\subsection{Demand, progress and the terminal price}

Orient each edge from left to right. On the current edge set \(E\) let
\((Bz)_{uv}=z_{L,u}-z_{R,v}\), and let \(b\) be \(+1\) on the left
and \(-1\) on the right. Write \(c\) for the input costs. The algorithm
maintains a scale \(t_e\) and a positive coefficient \(w_e\) for each live
edge, both initially one. Write
\[
 g=b-B^{\mathsf T}w,\qquad
 \|v\|_w=\sum_{e\in E}w_e|v_e|,\qquad V(z)=\|Bz\|_w .
\]
A perfect matching \(y\) gives \(g=B^{\mathsf T}(y-w)\), identifying
a matching with its incidence vector. This representation is required
only at query times.

\paragraph{Starting without a matching.}
The subgraph passed to a later call can lack every diagonal edge.
The initialization in \cite[Section~7]{Matoya} uses a matching list to
build \(b\). Supply the formal pairs \((i,i)\), \(0\le i<q\), for
this scan alone. They give the correct functional since
\(\sum_{i<q}(z_{L,i}-z_{R,i})=b^{\mathsf T}z\) for every \(z\).
The scan subtracting \(B^{\mathsf T}\mathbf 1\) uses the actual graph.
No formal pair is added to the live edge table. All endpoints of the formal
pairs are legal by feasibility. The list costs at most \(130q+40\)
operations to generate and \(q\le s\).
The proof of \code{Near.seed\_initial} establishes exactly the gain
invariant. The loop proof in \code{Engine.Ready.completeSeed} uses
feasibility solely as an existential hypothesis.

\paragraph{One iteration.}
Put \(K=U^{2H+2}\). The test will ensure \(L\ge16\) and \(K\le M\).
For every \(x,z\) the two queries must satisfy
\begin{equation}\label{eq:f-queries}
\begin{aligned}
 h'&=c-B\pi,\qquad \|h'\|_w\le\Gamma\le K\|c-Bx\|_w,\\
 g^{\mathsf T}d&\ge0,\qquad J_d>0,\qquad V(d)\le J_d,\qquad
 J_d|g^{\mathsf T}z|\le K(g^{\mathsf T}d)V(z).
\end{aligned}
\end{equation}
The program receives the scalars \(\Gamma,g^{\mathsf T}d,J_d\) and implicit representations of
\(h'\) and \(Bd\). Let
\[
 \delta=(16K^2)^{-1},\qquad \tau=\delta/8,\qquad
 \eta=\delta/64,\qquad A(t)=\max\{1/4,t\}.
\]
At each query we require
\begin{equation}\label{eq:f-coeff}
 u_e=1/A(t_e),\qquad |u_e-w_e|\le\tau w_e,\qquad
 M^{-4}/2\le w_e\le5.
\end{equation}
If \(\Gamma=0\), return \(E\). Otherwise add to the scales
\[
 \Delta=\begin{cases}
 -\eta Bd/J_d & \text{if } g^{\mathsf T}d\ge\delta J_d,\\
 \eta h'/\Gamma & \text{otherwise}.
 \end{cases}
\]
For each edge reported by the procedure below, delete it if its new
scale exceeds \(M^4\). Otherwise reset its coefficient to
\(M^{-30}\lfloor M^{30}/A(t_e)\rfloor\). All unreported coefficients
stay fixed. Update \(g\) at the affected endpoints before querying again.

\paragraph{Why the answer is exact.}
We recall the progress argument of \cite[Lemmas~2--3 and Proposition~4]{Matoya}
to make explicit the role of feasibility. Fix any initial optimum \(x^*\).
The elementary procedure of Section~\ref{sec:time} gives a price \(\pi^*\) with \(r^*=c-B\pi^*\ge0\) tight on
every optimum. Until \(x^*\) loses an edge,
\(\|\Delta\|_w\le\eta\) and
\((u-x^*)^{\mathsf T}\Delta\ge7\eta\delta/8\).
Indeed, in the first branch \(B^{\mathsf T}x^*=b\) gives the lower
bound \(\eta(\delta-\tau)\). In the second, put
\(z=\pi^*-\pi\), \(S=\|r^*\|_w\) on the live edges and \(\lambda=K\delta\).
Then \(h'=r^*+Bz\), \(\Gamma\le KS\), and
\[
 (w-x^*)^{\mathsf T}h'
 = S-g^{\mathsf T}z
 \ge (1-\lambda)S-\lambda\Gamma
 \ge ((1-\lambda)/K-\lambda)\Gamma .
\]
Replacing \(w\) by \(u\) costs at most \(\tau\Gamma\), as required.

Freeze each deleted scale at its last value. With \(E_{\rm in}\) the
initial edge set, use the potential
\[
 f(t)=\log A(t)+(t-A(t))/A(t),\qquad
 \Phi=\sum_{e\in E_{\rm in}}\big(f(t_e)-x_e^* t_e\big).
\]
For \(|v|\le A(t)/2\), the tangent to the logarithm at \(A(t+v)\)
majorizes \(f\) and gives
\(f(t+v)\ge f(t)+v/A(t+v)\). Using
\(|A(t+v)-A(t)|\le |v|\) and \(A(t+v)\ge A(t)/2\) gives
\(f(t+v)\ge f(t)+v/A(t)-2(v/A(t))^2\).
Since \(\sum_e u_e|\Delta_e|\le2\eta\), summing and bounding the
sum of squares by the square of the sum gives an increase of at least
\(7\eta\delta/8-8\eta^2\ge\eta\delta/2\). The logarithm occurs only
in the proof. By \eqref{eq:f-coeff} each live scale before an update is
at most \(3M^4\) and changes by at most \(2M^4\eta\).
Thus \(f(t_e)\le7L\) throughout. Also \(f(t)-t\le-1\) by the tangent at
one. If an edge of \(x^*\) first reached \(M^2\), then
\(\Phi\le 7ML-M^2<-M\), contradicting \(\Phi\ge-q\).
This argument applies to each optimum on the same execution, so all
survive. In particular a perfect matching exists at every query.

After \(j\) updates we have \(-q+j\eta\delta/2\le7ML\). Consequently
\begin{equation}\label{eq:f-budget}
 B_s=1+2^{15}K^4 M(1+7L)
\end{equation}
queries suffice, including the terminating one.
At termination positivity of all \(w_e\) forces \(c=B\pi\) on
\emph{every} live edge, even an edge belonging to no perfect matching.
This proves \eqref{eq:tight} without extracting a price vector
(\code{BinaryNear.exit} and \code{BinaryNear.engine}).
Every surviving perfect matching has cost \(b^{\mathsf T}\pi\).
Since an initial optimum survives, this also proves \eqref{eq:opt}.

\subsection{Local routines and the numerical test}

The next estimates have two roles. They bound the actual work on
accepted inputs and show that a computable size test eventually
accepts. The latter argument uses upper bounds defined arithmetically
even for sizes at which we will never build the structure.

For a nonnegative allowance write \(f\in\mathcal B_j\) if for some
integer \(a\ge0\) and every \(L\),
\(f(L)\le(L+2)^a U^j\). Call \(j\) a degree bound.
Finite sums take the maximum degree, products add degrees, and integer
division by \(U^i\) lowers a degree \(j\ge i\) to \(j-i\).
Here \(k\) is fixed, so all polynomials in \(L\) with nonnegative coefficients and
degrees depending on \(k\) belong to \(\mathcal B_0\).
The inequalities \(M<U^D\le 2^{5D}M\) give \(M\in\mathcal B_D\).

The root has edge limit \(m_1=M\) and index length \(n_b=128L\).
Set \(h=14D+1\), \(b_1=4h+1\), \(F=b_1^H\), and use a common
index length \(w_b=4^{H+1}128L+3\) for the connections between stages.
With \(r+1\) levels remaining, take
\[
 \ell=\ell_r=U^{Jr},\qquad N=3m_1+\ell+1 .
\]
One period permits \(\ell\) insertions or deletions in total.
Each insertion creates a new version. Point changes of \(g\) consume
no part of that budget. The bound \(N\) includes the initial endpoints,
one spare vertex and room for insertions.

\paragraph{Local results used from the predecessor.}
Here are the precise inputs to the recurrence. We use the
parameterized versions of \cite[Lemmas~6--7, Propositions~8--9 and
Section~6]{Matoya}, with \(5D\le L\), \(n_b\ge128L\),
\(1\le\ell\le N\le M^2\), positive capacities at least \(M^{-5}\)
and total capacity at most \(M^3\).
An inner graph may be nonbipartite. Here and below the capacity
of edge \(e\) is its current coefficient \(w_e\). The exception set
\(F_0\) in this local construction is unrelated to the forest in
Section~\ref{sec:isolation}.

\begin{enumerate}[label=\textup{(\roman*)}]
\item On the period's initial edges \(E_0\) put
\(D_S(x)=\sum_{e\in E_0\setminus S}w_e|c_e-(Bx)_e|\).
A single price \(\pi_0\) and exception set \(F_0\) satisfy
\[
 R_0=D_{F_0}(\pi_0)\le A_0D_S(x)
 \quad (|S|\le\ell,\ \text{all }x),\qquad
 |F_0|\le I=(2A_*+a_*)\ell ,
\]
where \(A_*\) is the simultaneous truncation loss,
\(a_*=3(1+16L)A_*\), and \(A_0=2a_*\).
The cost is at most \(\lfloor f_0N^2/\ell\rfloor\),
with \(A_*\in\mathcal B_1\) and \(f_0\in\mathcal B_8\)
(\code{Sizing.robust}, \code{Growth.loss}, \code{Growth.fee}).
Taking \(S\) to be the deleted initial versions shows
\(R_0\le A_0\|c-Bx\|_w\) throughout the period.
\item The surviving edges of \(E_0\setminus F_0\) are ordinary.
Under their deletions the algorithm maintains a refining tree of height
\(h\). If \(a_X\) is the ordinary cut capacity of a nonroot node \(X\),
every leaf vector \(z\) extends to values \(y\) on the tree satisfying
\[
 \sum_{X\ne o} a_X|y_X-y_{\mathrm{par}(X)}|
 \le \chi V_{\rm ord}(z).
\]
Here \(o\) is the root and \(V_{\rm ord}\) restricts variation to
ordinary edges. The loss \(\chi\) has degree one.
With local tables and initial credit included, the opening charge
\(Y\) is at most \(\operatorname{poly}_k(L+2)U^4N\) and the local
change charge \(X_0\) belongs to \(\mathcal B_1\).
These are \code{Canopy.launchCost} and \code{Canopy.assembleCost},
using \code{Ruler.open\_tree}, \code{Ruler.Valid.remove},
\code{Ruler.Valid.result}, \code{Growth.towerLoss},
\code{Growth.launch} and \code{Growth.assemble}.
\end{enumerate}

The static depths in these results depend on \(D\). To check the
specialization, the routing and repair depth is \(8D\) with logarithmic
size \(8L\), so \(2^{8L}<U^{8D}\). The unit instances for the protected
price have size at most \(N+N^2/\ell\le M^5\), and \(U^{5D}>M^5\)
suffices for the \(5D\) contractions. For the weighted tree
\(U^{14D}>(2U+1)M^{10}\) when \(U\le M\). At each layer the partition
bound of \cite[Proposition~9(b)]{Matoya} charges at most
\(\operatorname{poly}_k(L+2)UN\) units at rate
\(\operatorname{poly}_k(L+2)U^3\), giving the fourth power in \(Y\).
Both loss recurrences have an additive term of degree one and
multiply the previous loss by \(2+\lfloor C/U\rfloor\) with
\(C\in\mathcal B_1\). Thus any fixed number of these layers still gives
degree one. The formal hypotheses for these substitutions are
\code{Sizing.Range} and \code{Ruler.Wide}. This is where the
parameterized local results are needed, since Section~6 of
\cite{Matoya} displays the particular choice \(D=1536\).

\paragraph{Child, loss and capacity.}
All live edges other than ordinary ones are exceptional.
Mark their endpoints permanently within the period. For each nonroot
node \(X\) containing a mark, the algorithm saves a set \(\widehat X\)
and capacity \(t_X\) satisfying
\[
 X\subseteq\widehat X,\qquad
 X\cap Z=\widehat X\cap Z,\qquad
 w(\partial_{\rm ord}\widehat X)\le t_X\le2a_X ,
\]
where \(Z\) is the set of marks. Use the empty set and zero for an
unmarked node. New vertices outside the initial tree are singleton
leaves of zero ordinary degree. The child receives the exceptional
edges with costs \(c_e-(B\pi_0)_e\), and zero-cost edges from
marked nodes to parents with positive saved capacity. Its edge limit
and index length are
\[
 m'_1=(2h+1)(I+\ell),\qquad n'_b=4n_b .
\]
Indeed, each exceptional version needs at most two paths of length
\(h\) in addition to its own edge. At one height \(\sum_X a_X\) counts
each crossing edge twice. Thus the total capacity grows by a factor
at most \(4h+1=b_1\) per level. A positive saved capacity was the
capacity of a nonempty cut when saved, preserving the lower bound.

For clarity, the lift is
\(\mathcal L y=y_o\mathbf 1+
\sum_{X\ne o}(y_X-y_{\mathrm{par}(X)})\mathbf 1_{\widehat X}\).
On marked leaves the sum telescopes. On ordinary edges, the weighted
absolute column sums of the map from child differences to
\(B\mathcal L y\) are bounded by \(t_X\), even before cancellation.
This gives the child gain \(\mathcal L^{\mathsf T}g\) an incidence
representation whenever \(g\) has one. The price query lifts the child
price and adds \(\pi_0\), using \(\Gamma=R_0+\Gamma'\). The direction query compares the lifted
direction to the local directions
\(\mathbf 1_X-\mathbf 1_{\widehat X}\) with denominators \(a_X+t_X\).
Compare absolute gains per unit denominator, ignoring zero denominators
whose gains vanish by representability. Orient the winner to have
nonnegative gain, using \(d=0,J_d=1\) when all gains vanish.
A binary dictionary maintains the best local ratio.
By \cite[Lemma~5]{Matoya}, a common loss \(K'\) for the child gives
the parent loss
\begin{equation}\label{eq:f-loss}
 A_0+3\chi+K'\big(1+2\chi(1+A_0)\big).
\end{equation}
At the bottom the loss is \(m_1\). The spanning forest greedily joins components in
nonincreasing order of capacity, fitting costs exactly on forest edges.
Every edge of a fundamental path has at least the capacity of its
chord. Thus each weighted residual around a fundamental cycle is
bounded by the total weighted residual of any fit. Summing gives
the price bound. For a direction, decompose the leaf values into
a constant on each component and differences across fundamental
cuts. The gain of every component constant is zero. Each fundamental
cut has capacity at most \(m_1\) times that of its tree edge, giving
the same factor for the best cut ratio.
 The formulas for \(A_*\) and \(\chi\)
used in this computation are \code{Sizing.loss} and \code{Ruler.loss}
at \((D,n_b,L)\).

\paragraph{Test.}
Reject immediately if \(5D>L\). Descend the size recurrence, checking
\(N\le M^2\) at every internal level, and compute the loss on the way
back. Require in addition \(5F\le M\), \(K\le M\) and root loss at
most \(K\). This tests numbers only, before the graph routines run.
The capacity at any level is then at most \(5FM\le M^2\).
Root edge keys \(qu+v\) are below \(2^{2L}\). The bound
\(2h\,2^{n_b}+1<2^{2n_b}\) leaves room for height and type tags in the
child indices, and \(w_b\ge4^{r+1}n_b+3\) with \(r\) levels remaining.
These checks give the local hypotheses at every level
(\code{Gate.verified}, \code{Near.safe}).
The test costs at most
\[
 (H+1)\big(800000(D+1)^2+1000(L+JH+10)\big)
 +4000(D+L+b_1+H+1)
\]
by \code{Near.P.test\_time}. In particular, no trial run on the graph
is hidden in the test.

\subsection{The cost of a stage}

Rebuilding costs are amortized over edge edits. This alone would be
insufficient if every local step also triggered an edge edit at the
next level. The following accounting separates the frequent changes
of vertex gain from the less frequent changes of edges.

Let \((S,Z_0,E_1,G_1,Q)\) denote the five charges for initialization,
clearing, an edge edit, a point change of the gain and a query,
respectively. A stage that changes state writes a prefix \(u\) to a
list of connection changes. With nonnegative credit \(v\), the contract
for an edit or gain change is
\[
 \text{elapsed operations}+|u|+v_{\rm new}
 \le v_{\rm old}+\text{charge}.
\]
Initialization buys the initial credit. Clearing pays for all its writes,
and \(Q\) bounds query time plus outgoing message length.
Only the new prefix is replayed. The statements are \code{Stage.Done},
\code{Stage.Wiped} and \code{Stage.Answer} in \code{Stage.Spec}.

\begin{lemma}\label{lem:f-stage}
With \(r\) levels remaining the following degree bounds hold for
the allowances at every \(L\).
\begin{center}
\begin{tabular}{@{}lc@{\hspace{2em}}lc@{}}
\toprule
Quantity & Degree & Quantity & Degree\\
\midrule
Edge limit and \(Z_0\) & \(Jr+1\) & Common loss & \(2r+1\)\\
\(S\) & \(Jr+J+12+2r\) & \(E_1\) & \(2J+12+2r\)\\
\(G_1\) & \(r\) & \(Q\) & \(3\)\\
\bottomrule
\end{tabular}
\end{center}
On acceptance the charges satisfy the stage contract and the root
answers \eqref{eq:f-queries}.
\end{lemma}

\begin{proof}
We give the recurrence behind \cite[Lemma~11]{Matoya} to distinguish
the two depths in its application. Descending from the root, the edge
limit has the claimed degree since \(M<U^D\) and
\(I+\ell_r\in\mathcal B_{Jr+1}\). For all other columns work upwards.
At the bottom, the charges from \code{Stage.Bottom.spec} are
\[
 \big(20,\ 5,\ 120(m_1+1),\ 700(n_b+1),\
        53000(n_b+1)(m_1+1)^3\big).
\]
The cubic term pays for a maximum-capacity spanning forest and tests
of its fundamental cuts, including dictionary access and output
\cite[Section~4]{Matoya}. Isolates have zero gain at query times.
The edge limit now has degree one, proving the base case.

Consider a parent with \(r+1\) levels remaining.
Use primes for the child's charges and put
\(\bar E'=E_1'+20\), \(\bar G'=G_1'+20\) for list processing.
The following quantities are the allowances in
\code{Epoch.Plan}. Write \(S_*\) for opening a period, \(E_*\) for
the direct edit charge before rebuilding and \(G_*\) for the local
gain charge.
\begin{align*}
 C&=10^6(n_b+h+1)^2,\qquad C'=C(\bar G'+1),\\
 B_*&=h\big(2(10L+2)+1\big)(n_b+1),\\
 G_*&=C'(X_0+1)+C,\qquad E_*=3G_*+(4B_*+1)\bar E',\\
 S_*&=\lfloor f_0 N^2/\ell\rfloor+C'(Y+4N+10)+S'
                 +(E_*+100)I+500,\\
 Z_0&=4000(n_b+1)(N+I+\ell+1)+Z'_0 .
\end{align*}

The different multipliers on \(\bar G'\) and \(\bar E'\) are essential.
Local work includes moving vertices during splits and updating saved
gain sums. Only changes of marked paths and saved cuts need extra
child edge edits. At each height the larger part keeps its name, so a
mark moves to a newly named part at most \(n_b\) times. Between changes
of marks or their parts, replacing a saved capacity when
\(2a_X<t_X\) more than halves it. Positive capacities are in
\([M^{-5},M^5]\), permitting at most \(10L+1\) such decreases including
a final drop to zero. The two credit inequalities of
\code{Canopy.Changed} charge local work to \(X_0\) and the smaller list
of child changes to \(B_*\) per new mark. Two endpoints and a removal
and insertion give the factor four. The exceptional edge itself needs
one further edit. The \(I\) initial exceptions are charged at opening.

The remaining recurrence is
\begin{align*}
 R_*&=1+\left\lfloor(S_*+2Z_0+10000)/\ell\right\rfloor,\\
 S&=S_*+1000,\quad E_1=E_*+R_*+1000,\quad G_1=G_*+1000,\\
 Q&=Q'+4000(n_b+h+1).
\end{align*}
A completed period's \(\ell R_*\) covers its successor, and unused
credit can be discarded. These inequalities hold for actual operations,
including changes between periods, by \code{Roll.spec} applied to the
child contract. Induction gives \code{Chain.spec}.

To check the degrees, put \(z=J(r+1)+1\). Both \(N\) and \(Z_0\)
have degree at most \(z\), and \eqref{eq:f-loss} increases the loss
degree by at most two. The protected price costs degree
\(8+2z-Jr=Jr+2J+10\). The tree part of opening costs at most \(z+4+r\).
The degrees of \(G_*,E_*\) are bounded by \(r+1,2J+12+2r\), respectively.
Multiplying the latter charge by \(I\) gives degree at most
\[
 2J+12+2r+Jr+1\le J(r+1)+J+12+2(r+1).
\]
This also covers \(S'\) and all other opening terms. Subtracting \(Jr\)
for the division by \(\ell\) gives precisely \(2J+12+2(r+1)\) for
the rebuild charge. The query adds only a term of degree zero.
This proves the table (\code{Growth.fees}, \code{Growth.lossBound}).
The numerical test now gives the last assertion.
\end{proof}

\subsection{Reports and total cost}

A nonzero update may change every scale. The representation in
\cite[Section~7 and Lemma~10]{Matoya} processes it by messages.
Each edge row uses at most \(b_1=4h+1\) inputs at a level, since each
endpoint has a current and a saved part at each height, with one
extra position for the exceptional case. Choosing one position at
each level gives a forest. The \(F=b_1^H\) forests decompose the
contribution to edge \(e\) into pairs \((x_{ei},a_{ei})\) with
\[
 \sum_i x_{ei}=\Delta_e,\qquad |x_{ei}|\le a_{ei},\qquad
 \sum_e w_e\sum_i a_{ei}\le\eta .
\]
Indeed the lift bounds absolute contributions before cancellation,
and the multiplier in either branch normalizes their weighted sum.
The identities are \code{Root.Transfers.pulse}
and \code{Forest.message\_total}.

Accumulate both coordinates from the last reset. If \(A_{ei}\) is the
accumulated second coordinate, report \(e\) once whenever some
\(Fw_eA_{ei}\ge\eta\). To implement this comparison, a link with
multiplier \(v\ne0\) reads the parent's pair \((x,a)\) as
\((vx+b',|v|a+c')\). Upon changing the link, choose the two offsets to
preserve the old reading. A test \(a_{\rm child}+\theta\ge0\) passes up
with threshold \((c'+\theta)/|v|\). A binary dictionary at each parent
stores the maximum threshold and a witness. Starting at leaves with
\(-\eta/(Fw_e)\) permits enumeration by removing each witness from all
forests in a temporary copy, with one final unsuccessful test.
Only affected ancestor paths change.

At a reset, bisection of \([0,8]\) for \(3+30L\) steps implements the
rounding, in at most \(92(3+30L)+24\) operations
(\code{Round.P.grid\_time}). On a surviving edge this gives
\(|w_eA(t_e)-1|\le M^{-26}\le\eta\) and the range in \eqref{eq:f-coeff}.
An unreported edge has weighted displacement since reset below
\(\eta\). Since \(A\) is 1-Lipschitz, the relative error is bounded by
\(2\eta/(1-2\eta)\le\tau\). Each report removes at least \(\eta/F\)
from \(\sum_e w_e\sum_i A_{ei}\) before any coefficient change.
The sum starts at zero and increases by at most \(\eta\) per update,
so \(j\) updates yield at most \(Fj\) reports.

\begin{proof}[Proof of Theorem~\ref{thm:filter}]
The query contract and reporting bounds establish the hypotheses of
the progress argument. It remains to check eventual acceptance and
the full operation count.

At the root Lemma~\ref{lem:f-stage} gives loss degree \(2H+1\).
Since \(U\) eventually dominates every fixed polynomial in \(L\),
this loss is eventually at most \(K\). Also \(2H+2<D\) gives
\(K\le M\) eventually. Every internal \(N\) has degree at most
\(D+1<2D\), so \(N\le M^2\) eventually by \(U^D\le2^{5D}M\).
There are only \(H\) levels, and \(5D,5F\) are fixed.
This proves eventual acceptance (\code{Near.passes\_eventually}).

Each connection change, message, reset or report search costs at most
\[
 W=6000(H+1)(w_b+b_1+1)(F+1)+111\in\mathcal B_0
\]
by the operation bounds in \code{Forest/Times.lean} and
\code{Engine.Size.cost}. Multiplying
the stage credit inequalities by \(W\) pays for the emitted lists
and their processing. Use the root charges and put
\begin{align*}
 I_0&=WS+(W+5000(n_b+w_b+1))(M+1),\\
 R_b&=5W+1400w_b+3000L+5000,\qquad Q_0=WQ+R_b+100W+3000,\\
 R_1&=R_b+W\big(2(E_1+20)+4(G_1+20)\big)+800,\\
 T_f&=(151w_b+250)M+100 .
\end{align*}
A report deletes an old version and may insert one new version,
requiring at most four endpoint gain changes. The final collection
scans the input list once. Thus \code{Engine.Size.total} charges at most
\[
 I_0+(Q_0+40)B_s+R_1 F B_s+T_f+1000 .
\]
Setup, including the formal pairs and conversions of \(K,M,F\) by
repeated addition, costs degree at most \(D\)
(\code{Near.P.run\_time}, \code{Near.P.seed\_time}).
Initialization costs degree \(D+J+12+2H\), each query degree three
and each report degree \(2J+12+2H\).
By \eqref{eq:f-budget}, the largest degree is
\[
 (D+8H+8)+(2J+12+2H)=e .
\]
The formal bounds are
\code{BinaryNear.P.certified} and \code{Near.normal\_bound}.

Finally, absorb any fixed polynomial overhead by increasing \(a_k\)
to \(a\). For all sufficiently large \(L\),
\((L+2)^a2^{5e}\le2^{\lfloor L/D\rfloor}\), hence the bound is at most
\(2^{(e+1)\lfloor L/D\rfloor}\). The identity
\[
 (p+1)D-p(e+1)=4k(32k-21)>0
\]
gives the claimed \(p\)-th power comparison.
\end{proof}

\section{From the filter to both matching objectives}\label{sec:time}

\subsection{One size test and a finite exceptional range}

On a feasible simple graph start with \(L=16\), \(M=2^{16}\).
Perform \(s+2q\) tests, increasing \(L\) by 16 and multiplying \(M\)
by \(2^{16}\) only while \(M<s+2q\). Even an increment of one in
\(M\) on each unsuccessful test would suffice. At termination
\begin{equation}\label{eq:size}
 s+2q\le M=2^L\le 65536(s+2q+1)\le196608(s+1),
\end{equation}
where we used \(q\le s\). Computing this pair costs \(O(s+1)\).
Call \(\Ready_k(L)\) once. If it accepts, apply
Theorem~\ref{thm:iso} with the filter of Theorem~\ref{thm:filter}.
If it rejects, solve the instance by the following augmenting path
procedure. We call the combined algorithm \(\mathsf{MinSimple}_k\).

\paragraph{The elementary branch and a dual witness.}
For any feasible simple instance give edge \(e\) score
\(a_e=b_0-c_e\), where \(b_0=1+2\sum_e |c_e|\).
One extra edge outweighs any difference of original costs. Maintain
nonnegative labels \(\alpha_u,\beta_v\) with slack
\(\alpha_u+\beta_v-a_{uv}\ge0\), and a matching on tight edges.
Initially the matching is empty, all \(\alpha_u\) are the maximum
of zero and all scores, and all \(\beta_v=0\). Unmatched right labels
remain zero. Unmatched left labels have a common value \(\mu\) with
all left labels at least \(\mu\).

Grow an alternating forest from all unmatched left vertices. Write
\(X,Y\) for the reached left and right sets, adding a reached matched
right vertex and its mate together. Before augmentation
\(|X|>|Y|\), so feasibility gives an edge from \(X\) to the complement
of \(Y\). Let \(\rho\) be the minimum slack of these edges.
Decrease \(\alpha\) on \(X\) and increase \(\beta\) on \(Y\) by
\(\min(\rho,\mu)\). Only the candidate slacks decrease and the matched
edges stay tight. A change by \(\mu\) would make every unmatched label
zero, exhibiting equality between the current score and the sum of
all labels. That sum bounds the score of every matching. This would
contradict the score advantage of a perfect matching. Thus
\(\rho<\mu\). A minimizing edge becomes tight. Extend the forest at
its right endpoint or augment along the resulting path if that endpoint
is free.

After \(q\) augmentations the score is maximal. The price
\(\pi_L^*=b_0-\alpha,\ \pi_R^*=\beta\) has nonnegative reduced costs
equal to the slacks. Any perfect matching has cost
\(b^{\mathsf T}\pi^*\) plus its sum of slacks. This proves the common
dual witness used in Section~\ref{sec:filter}, independently of the
branch selected. The implementation keeps slacks and references to
the lists for reversing alternating paths. Per search it spends
\(O((q+1)(s+1))\) on coverage checks and at most \(q+1\) extensions
of \(O(s+1)\) operations each by scanning the edge list.
The bound including the initial score computation is
\(1200(s+1)^3\) (\code{BinaryNear.P.quick\_time}).

\begin{proposition}\label{prop:simple}
For each fixed \(k\ge1\), \(\mathsf{MinSimple}_k\) returns a
minimum-cost perfect matching on every feasible simple graph. Its
charge \(T_s\) satisfies \(T_s^{4k}\le A'_k(s+1)^{4k+1}\).
\end{proposition}
\begin{proof}
Both branches are correct. In the accepting branch the total cost,
including measurement and testing, is bounded by a polynomial in
\(L+2\) times \(U^e\), since \(M<U^D\), \(D<e\). The last assertion
of Theorem~\ref{thm:filter} and \eqref{eq:size} give the desired
inequality at all sufficiently large \(L\). Only finitely many
smaller levels remain, and \(s\le 2^L\) at each. The numerical bounds
for both branches there are independent of the input costs. Enlarging
\(A'_k\) once covers them.
\end{proof}

The exceptional range is very large. Already \(5D=7680\) at \(k=1\).
For \(s\le2^{7600}\), \eqref{eq:size} implies \(L<7680\), so the
test rejects for every plan. Conversely, the accepting branch really
does occur on arbitrarily large instances. For example, on \(m\)
disjoint edges the construction below has \(2m\) active vertices
and \(4m\) simple edges for either objective. Its level grows without
bound, so both tests eventually accept.

\subsection{Unrestricted cardinality via two copies}

For arbitrary weights \(w\), let \(\mathsf{Max}(w)\) be the following
procedure. Assign consecutive labels to vertices present in the edge
list, keeping the two sides distinct. Make a left and a right copy of
each label. Add every diagonal \(aa\) with cost zero. For each input
record \(i\) with labeled endpoints \(a,b\), add edges \(ab,ba\)
each of cost \(-w_i\). Give them identifiers \(4i,4i+1\) and give
diagonal \(aa\) identifier \(4a+2\). For each ordered pair retain a
cheapest record, breaking ties by first occurrence. Run
\(\mathsf{MinSimple}_k\) and return just its forward records,
translated back to the input. The diagonals ensure feasibility.
Replacing any parallel edge by the chosen representative preserves
its endpoints and never increases cost.

If the largest weight of an input matching is \(W^*\), taking forward
and reverse copies of such a matching and completing with diagonals
gives cost \(-2W^*\) before removing parallel edges. Conversely the
forward and reverse records of any perfect matching each give a
matching in the input, each of weight at most \(W^*\). Hence the
minimum after removing parallel edges is exactly \(-2W^*\).
Both directions attain \(W^*\), so the forward answer suffices.

\paragraph{The complete program.}
Compute
\[
 b_0=1+2\sum_{e\in E}|c_e|,\qquad
 A=\mathsf{Max}(c),\qquad P=\mathsf{Max}(b_0-c).
\]
Restore the costs of \(P\) by the same involution \(w\mapsto b_0-w\).
If a matching has at least one more edge than another, its transformed
weight is larger by at least \(b_0-2\sum_e|c_e|=1\).
Among matchings of equal cardinality the smaller cost wins. Return
\(P\) as the first answer exactly when \(|P|=n_L=n_R\), and
\(\mathsf{none}\) otherwise. Return \(A\) as the second answer.
This also gives the empty perfect matching when both sides are empty.

\subsection{Paying for parallel records and isolated vertices}

Only the keys present in the list are initialized. A scan writes initial
values for endpoint keys, followed by a scan numbering new keys. A
second table associates identifiers with original records. A third
uses \(qu+v\) on the relabeled graph to retain one winner per pair.
A preliminary pass initializes the used buckets before any comparisons.
Every pass makes a bounded number of scalar operations and single-cell
accesses per record. Thus even a very large declared side size requires
no traversal of isolated vertices.

With \(d\) distinct input endpoint pairs, there are at most \(2d\)
active vertices and at most \(2d\) distinct off-diagonal ordered
pairs. Each simple instance therefore has at most \(4d\) edges.
Writing \(x\) for the sum of the two simple solver costs, the charges
of the scans, table accesses and output conversions give
\[
 T\le x+11000(m+1),\qquad
 x^p\le A''_k(d+1)^{p+1},\quad p=4k .
\]
The second estimate follows from Proposition~\ref{prop:simple} and
\((x_1+x_2)^p\le2^p\max(x_1^p,x_2^p)\). With \(d\le m\), another
application gives~\eqref{eq:power}. For \(m\ge1\) and
\(4k\varepsilon\ge1\), taking the \(p\)-th root and using
\(m+1\le2m\) proves the operation bound in Theorem~\ref{thm:main}.
The additive constant covers \(m=0\).

\begin{corollary}\label{cor:support}
For \(4k\varepsilon\ge1\) the same program has cost
\(O_k(1+m+d^{1+\varepsilon})\). If \(2k\varepsilon\ge1\), it also
has cost \(O_k(1+m\min(m,n)^\varepsilon)\).
\end{corollary}
\begin{proof}
The first claim follows by taking the root in the bound on \(x\).
For the second use the first with exponent slack \(\varepsilon/2\).
Since \(d\le m\) and \(d\le n_Ln_R\), we have
\(d^{1+\varepsilon/2}\le m\min(m,n)^\varepsilon\) for \(m\ge1\).
\end{proof}
In particular \(\varepsilon=1/2\) in the second estimate recovers
the \(O(1+m\sqrt n)\) bound for every \(k\ge1\).

\section{Polynomial lengths for the same execution}\label{sec:bits}

A short arithmetic computation can create very long numbers by repeated
squaring. In particular, an operation bound alone cannot justify the
strong polynomiality assertion. We give a separate size argument. Its
degree will be independent of the depth chosen for \(\varepsilon\).

\subsection{What is counted}

Let \(\ell(x)\) denote the binary digit count of a natural number, with
\(\ell(0)=1\). For \(c=a/b\) in lowest terms with \(b>0\), put
\(\lambda(c)=1+\ell(|a|)+\ell(b)\). Use
\[
 B_{\rm in}=\ell(n_L)+\ell(n_R)+
 \sum_{(i,u,v,c)\in E}\big(\ell(i)+\ell(u)+\ell(v)+\lambda(c)\big).
\]
This is a sum of field lengths. A self-delimiting encoding changes it
by at most a constant factor. The trace records the operands and
results of scalar arithmetic, the operands of comparisons, and numerical
indices including array addresses and iteration counters. A reference
operation need not expand the object it refers to. Induction on
evaluation gives at most three numbers per charged operation. The trace
is an observation of the semantics and consumes no storage in the
algorithm.

First use a blank store. In a second execution from arbitrary initial
scratch cells, every key that will be read has been written before
its first read. More precisely, after the initialization pass on each
set of keys the two stores agree there. The subsequent scans read
only those keys and write equal values, preserving agreement. The
endpoint, record and winner tables thus give identical results and
numerical traces, including at the second invocation of
\(\mathsf{Max}\). Remaining computations are pure. This proves
independence for the answers, time and trace, without requiring the
final stores to agree at unused keys.

\subsection{A fixed set of ranks}

Use the denominator argument of~\cite{Matoya}. For a clock
\(t\ge B_{\rm in}\), let
\[
 S_i(t)=[2(t+1)]^{i+1}\qquad(0\le i\le8).
\]
Maintain positive integers \(d_0\mid d_1\mid\cdots\mid d_8\) with
\(d_i\le2^{S_i(t)}\). A number \(x\) fits rank \(i\) if
\[
 |x|\le 2^{S_i(t)}\quad\text{and}\quad d_i x\in\mathbb Z .
\]
At the start set all \(d_i\) equal to the product of the input
denominators. The input fits rank zero, since the logarithm of this
product and the digit count of each field are at most \(B_{\rm in}\).
The clock and the denominators are used only in the proof. As the
clock advances and denominators become multiples of their former
values, all old certificates remain valid.

\begin{lemma}\label{lem:ranks}
For operand ranks \(i,j\), the following output ranks are valid
whenever they are at most eight. The clock need advance by at most one
per scalar operation.
\[
\begin{array}{c|cccc}
 \text{operation}& +,- & \text{product} & \text{field quotient} &
 \text{index quotient}\\ \hline
 \text{rank}&\max(i,j)&\max(i,j,1+\min(i,j))&\max(i,1+j)&i
\end{array}
\]
\end{lemma}
\begin{proof}
Addition and subtraction use divisibility and the one extra bit
available at the next clock. For a product, let the lower-ranked
operand have rank \(a\) and let the output rank be \(b>a\). Write
that operand as \(z/d_a\). Multiply every denominator strictly above
rank \(a\) by \(d_a\). This clears the product at rank \(b\). For
division let \(a\) be the divisor rank and \(b>a\) the output rank.
For a nonzero divisor \(z/d_a\), multiply the same denominators by
\(|z|\). This works because the dividend already fits rank \(b\).
The reciprocal has absolute value at most \(d_a\). In both cases
\[
 |z|\le2^{2S_a(t)},\qquad
 S_i(t)+2S_a(t)\le S_i(t+1)\quad (i>a).
\]
The second inequality follows by expanding
\((2(t+1)+2)^{i+1}\). It bounds growth of all changed denominators
and of the result. The zero case returns zero. An index quotient is
a natural number no larger than the dividend.
\end{proof}

\subsection{Checking the ranks on the program}

Assign separate ranks to fields of products and alternatives, and one
element specification throughout a list, trie or array. A program
certificate takes every input satisfying its field bounds to an output
satisfying its specified bounds at a later clock, while bounding all
trace entries by rank eight. The increase of the clock is at most the
charge. Certificates compose because earlier values still fit at
the later clock. For a branch, take a common bound on both outputs.
For a scan or loop, check its initial accumulator and preservation
by the body for one iteration. Induction on the number of iterations
then gives the certificate. In particular multiplying an accumulator
by the same fixed factor repeatedly needs only one rank above the
factor, regardless of the exponent.

\begin{lemma}\label{lem:certificate}
For every fixed \(k\ge1\), the entire program described above admits
such a certificate, with initial rank zero and maximum rank eight.
\end{lemma}
\begin{proof}
We describe the two inductions and the finite arithmetic checks. The
following are upper bounds at the interfaces of the recursive routines.
The full field assignments and checks are in
\code{Near/Grades.lean}, \code{Near/StageGrades.lean} and
\code{BinaryNear/Certified.lean}.
\begin{center}\small
\begin{tabularx}{.98\linewidth}{@{}lX@{}}
\toprule
Interface & Field bounds\\
\midrule
Stage input & Identifiers and endpoints 4, costs, coefficients and gains 3, level 1\\
Size request & Index length and \(L\) at 1, edge limit 6, level 1\\
Query result & Numerical values 4, message level 1, address 4\\
Reporting forest & Index 4, link multiplier 3, signed and absolute accumulated changes 7, thresholds 7\\
\bottomrule
\end{tabularx}
\end{center}

In the reporting forest a candidate has ranks \((4,7)\) for its
index and threshold. A new layer uses link indices of rank four,
multipliers of rank three and corrections of rank seven. Thus
\(y-vx\) with \(x,y\) of rank seven and \(v\) of rank three stays
at rank seven. Transporting a threshold by division by \(|v|\)
also stays there. At a report the reciprocal of a rank-seven
clipped scale may reach rank eight. The search for its rounded
coefficient returns the selected grid value, built from the grid
parameters. The rank-eight value is used in comparisons and is never
fed back as a new cost.

The base forest checks construction, reading, candidate selection,
writing and updating. At the successor step keep the child's internal
bounds fixed and apply the five child certificates, checking only the
added layer with Lemma~\ref{lem:ranks}. For the dynamic stages the
base and successor checks cover seven operations, including parameter
construction. In the successor check the edge and coefficient sent
to the child have bounds \(((4,4,4,3),3)\), edit messages have
\((1,4,4,3)\), and query messages have \((1,4,4)\). The child
state retains its own component bounds. Neither induction promotes
all of a child's fields by one rank when adding a layer.

The finite checks are the proofs for \code{ForestZero},
\code{ForestSucc}, \code{StageZero} and \code{StageSucc} in the
development. They apply the scalar rules and the composition rules
above to the syntax of the indicated bodies. Substitution of the two
induction results into the check of \code{BinaryWhole} covers the
size test, both solution branches, the residue tests, component
tables, recovery and outer scans. This yields \code{BinaryNear.certified}
without any hypotheses about subroutines.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Choose \(k\ge3\) with \(4k\varepsilon\ge1\) and set \(p=4k\).
Correctness and the operation count follow from Section~\ref{sec:time}.
Put \(X=\max(B_{\rm in}+1,T)\). At the final clock,
\(t\le B_{\rm in}+T\) and \(S_8(t)\le4^9 X^9\).
Every recorded number has a positive denominator at most
\(2^{S_8(t)}\) and an absolute numerator at most \(2^{2S_8(t)}\).
Reduction cannot increase either. Thus the bit lengths, individually
and in total, are at most
\[
 F_*X^9,\quad 3F_*X^{10},\qquad F_*=4\cdot4^9+3 .
\]
Since \(B_{\rm in}\ge m\), \eqref{eq:power} gives
\(X^p\le(A_k+1)(B_{\rm in}+1)^{p+1}\).
For \(a\in\{9,10\}\), we have \(a(p+1)\le p(a+1)\), so
\[
 X^a\le(A_k+1)^a(B_{\rm in}+1)^{a+1}.
\]
This proves the two exponents with one enlarged constant. Embedding
rational records into the reals preserves their order, sums and
endpoint data. Both output lists are drawn from these records,
so they lift exact rational answers. The trace from the blank
execution works for all initial stores, as proved above.
\end{proof}

The two output lists also admit a self-delimiting encoding of length
at most \(4B_{\rm in}\). For a field of \(j\) digits use \(j-1\)
ones and a zero followed by the \(j\) digits. Pay one sign bit and
one continuation bit per edge. Since neither answer repeats a record,
the two lists together with two end markers and one presence bit
use at most \(4(B_{\rm in}-2)+3\) bits. Serialization is separate
from the operation count.

\section{Formalization and reproducibility}\label{sec:formal}

The accompanying
\href{\repo}{Lean 4 development} uses Lean and Mathlib v4.24.0.
The main theorem is
\begin{center}
\href{\repo/blob/main/BinaryNear/Main.lean\#L312}{%
\texttt{WM.weighted\_bipartite\_matching\_strong}}.
\end{center}
It quantifies over \(\varepsilon\), then chooses a plan and a constant,
then quantifies over all real instances. The unique observed run is
the pair of answers and time, even when many different matchings are
optimal. An additional clause identifies a single rational list
lifting to the trace for every initial store. The more elementary
edge-list statement and the output size result are corollaries in
\src{Tests/Interface.lean}{Tests/Interface.lean}.

\paragraph{From syntax to a theorem.}
The pure language \code{Machine.Code} and stateful language
\code{Machine.Cmd} carry mathematical functions as type indices.
Evaluation inspects the program constructors. A separate proof
identifies the value projection with the index. There is no instruction
for calling an arbitrary function with a stipulated cost. The real
semantics uses classical mathematics. The theorem concerns this
high-level pseudocode, with no assumptions on register layout, machine
word size or floating-point rounding. In particular the cost of running
a proof checker is unrelated to \(T\).

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Part of the argument & Representative source files, linked to the repository\\
\midrule
Filter guarantees &
\src{Near/Seed.lean}{Near/Seed},
\src{BinaryNear/Tight.lean}{BinaryNear/Tight},
\src{BinaryNear/Reduce.lean}{BinaryNear/Reduce}\\
Tests and contraction &
\src{BinaryNear/Buckets.lean}{BinaryNear/Buckets},
\src{BinaryNear/Sparse.lean}{Sparse},
\src{BinaryNear/Merge.lean}{Merge},
\src{BinaryNear/Rounds.lean}{Rounds}\\
Charge for recovery &
\src{BinaryNear/Process.lean}{BinaryNear/Process},
\src{Near/PeelCode.lean}{Near/PeelCode},
\src{Near/Restore.lean}{Restore}\\
Size and time &
\src{Near/Test.lean}{Near/Test},
\src{Near/Account.lean}{Account},
\src{BinaryNear/Time.lean}{BinaryNear/Time},
\src{Tests/Support.lean}{Tests/Support}\\
Trace and bit lengths &
\src{BitBound/Trace.lean}{BitBound/Trace},
\src{Near/Trace/Invariance.lean}{Near/Trace/Invariance},
\src{BinaryNear/Certified.lean}{BinaryNear/Certified},
\src{BinaryNear/Main.lean}{Main}\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Checking the artifact.}
The earlier libraries come from
\href{https://github.com/tomabou/bi_matching_strong/tree/d7a60450574ab857397865a1bceada6787fdeb0a}{%
\texttt{tomabou/bi\_matching\_strong} at \texttt{d7a6045}}.
The proof input manifest \code{PROOF-SHA256SUMS} has SHA-256 digest
\begin{center}
{\footnotesize\ttfamily b589983d26454af1565366421910d7dad295b4f7742255157ced688878223372}.
\end{center}
The \href{\repo/tree/main/verification/near}{verification guide}
records the checks. The command
\code{bash verify-binary.sh} checks the main library, the interface
and auxiliary corollaries, and then replays the project's logical
declarations through the Lean kernel. Of 19,596 replayed declarations,
15,439 in 664 project modules are reachable from the integrated theorem.
\par The reported axioms are \code{propext}, \code{Classical.choice} and
\code{Quot.sound}. The replay reuses the external environment and
the same Lean kernel. It does not certify the compiler or the
translation of the mathematics into the definitions.

The small-instance checks compare 3,144 rational evaluations with
exhaustive optima, using 786 instances, \(k=1,3\) and two initial
stores. For example, on the cost matrix
\(\left(\begin{smallmatrix}5&3\\1/2&-1/2\end{smallmatrix}\right)\)
the cheapest perfect matching uses the off-diagonal entries and
costs \(7/2\). The heaviest unrestricted matching uses just the edge
of weight 5. The recorded charges on this input are 79,324 and 81,116
for the two choices of \(k\). The checks use a specialization proved equivalent on
the elementary branch. A separate finite experiment checks binary
isolation with an exhaustive substitute for the filter. Neither
experiment tests the asymptotic running time. The result for all
sizes follows from the program proof.

\section{Discussion}

The reduction separates two questions about an optimal face. The first
is how to certify that every perfect matching remaining in a subgraph
is optimal. The second is whether the certificate also constrains
edges unrelated to that face. The latter information allows the
algorithm to make progress on a purely graph-theoretic quantity, the
number of surviving edges outside the forest. In particular, a filter
can be useful without deciding membership of each edge in the union
of optima.

The costs of this reduction and of the filter have different
implications. If filtering a graph with \(s+2q\le M\) took
\(O(M\log^a M)\) operations uniformly at the original and binary
costs, the same reduction would use
\(O(M\log^{\max(a+9,10)} M)\) operations for \(M\ge2\).
The polynomial slack in our bound comes from the dynamic hierarchy.
For fixed depth its query loss and rebuilding costs can both be made
small powers of the problem size. Letting the depth depend on the
input would require explicit uniform bounds on the constants in
the stage estimates, the wiring size and the acceptance threshold.
This leaves open whether the same approach gives a single strongly
polynomial algorithm with polylogarithmic overhead.

A second question concerns exact arithmetic. The outer isolation
argument uses only addresses, binary costs and the filter specification.
The normalized updates inside the filter use products and quotients
of real scalars. It would be useful to know whether a comparable
filter can be implemented with only addition, subtraction and
comparison on the input costs and prices.

\paragraph{AI assistance.}
OpenAI tools, including Codex, assisted with mathematical reasoning,
the Lean formalization, literature searches, drafting and verification
of the manuscript and accompanying files.


\clearpage
\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{4pt}
\bibitem{Capacity}
M.~Abdulaziz and T.~Ammer.
A formal analysis of capacity scaling algorithms for minimum-cost flows.
\arx{2602.03701v2}, 2026.

\bibitem{PD}
M.~Abdulaziz, T.~Ammer and C.~Madlener.
Formal primal-dual algorithm analysis.
\arx{2604.20807v2}, 2026.

\bibitem{Dual}
J.~van den Brand, L.~Chen, R.~Kyng, Y.~P.~Liu, S.~Meierhans,
M.~Probst Gutenberg and S.~Sachdeva.
Almost-linear time algorithms for decremental graphs: Min-cost flow and more via duality.
\arx{2407.10830v1}, 2024.

\bibitem{Det}
J.~van den Brand, L.~Chen, R.~Kyng, Y.~P.~Liu, R.~Peng,
M.~Probst Gutenberg, S.~Sachdeva and A.~Sidford.
A deterministic almost-linear time algorithm for minimum-cost flow.
\arx{2309.16629v1}, 2023.

\bibitem{vdb}
J.~van den Brand, Y.~T.~Lee, D.~Nanongkai, R.~Peng, T.~Saranurak, A.~Sidford,
Z.~Song and D.~Wang.
Bipartite matching in nearly-linear time on moderately dense graphs.
\arx{2009.01802v2}, 2021.

\bibitem{Chen}
L.~Chen, R.~Kyng, Y.~P.~Liu, R.~Peng, M.~Probst Gutenberg and S.~Sachdeva.
Maximum flow and minimum-cost flow in almost-linear time.
\arx{2203.00671v2}, 2022.

\bibitem{FGT}
S.~Fenner, R.~Gurjar and T.~Thierauf.
Bipartite perfect matching is in quasi-NC.
In \emph{Proceedings of the 48th Annual ACM Symposium on Theory of Computing},
754--763, 2016. \doi{10.1145/2897518.2897564}. \arx{1601.06319v2}.

\bibitem{FT}
M.~L.~Fredman and R.~E.~Tarjan.
Fibonacci heaps and their uses in improved network optimization algorithms.
\emph{Journal of the ACM} 34(3), 596--615, 1987. \doi{10.1145/28869.28874}.

\bibitem{GT}
H.~N.~Gabow and R.~E.~Tarjan.
Faster scaling algorithms for network problems.
\emph{SIAM Journal on Computing} 18(5), 1013--1036, 1989. \doi{10.1137/0218069}.

\bibitem{HK}
J.~E.~Hopcroft and R.~M.~Karp.
An \(n^{5/2}\) algorithm for maximum matchings in bipartite graphs.
\emph{SIAM Journal on Computing} 2(4), 225--231, 1973. \doi{10.1137/0202019}.

\bibitem{Kuhn}
H.~W.~Kuhn.
The Hungarian method for the assignment problem.
\emph{Naval Research Logistics Quarterly} 2(1--2), 83--97, 1955.
\doi{10.1002/nav.3800020109}.

\bibitem{Matoya}
K.~Matoya.
Strongly polynomial weighted bipartite matching in \(O(m\sqrt n)\) operations.
Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.05948v2}{\nolinkurl{hexagon:2612.05948v2}}.

\bibitem{MVV}
K.~Mulmuley, U.~V.~Vazirani and V.~V.~Vazirani.
Matching is as easy as matrix inversion.
\emph{Combinatorica} 7, 105--113, 1987. \doi{10.1007/BF02579206}.

\bibitem{Orlin}
J.~B.~Orlin.
A faster strongly polynomial minimum cost flow algorithm.
\emph{Operations Research} 41(2), 338--350, 1993.
\doi{10.1287/opre.41.2.338}.

\bibitem{SY}
Z.~Song and S.~Yue.
Deterministic strongly polynomial maximum flow in almost-linear time.
Hexagon preprint, 2026.
\href{https://hexagonmath.org/2612.06531v1}{\nolinkurl{hexagon:2612.06531v1}}.

\bibitem{ST}
O.~Svensson and J.~Tarnawski.
The matching problem in general graphs is in quasi-NC.
In \emph{Proceedings of the 58th IEEE Symposium on Foundations of
Computer Science}, 2017. \doi{10.1109/FOCS.2017.70}. \arx{1704.01929v2}.

\bibitem{Wice}
A.~Wice.
Maximum flow and minimum-cost flow in near-linear time.
\arx{2612.21496v1}, 2026.
\end{thebibliography}
\endgroup
\end{document}